\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,xcolor}
\definecolor{ink}{HTML}{174965}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\usepackage{fancyhdr}
\allowdisplaybreaks
\title{\color{ink}\bfseries Spanning trees with prescribed edges or degrees under a circular edge permutation}
\author{Akram Younso\\{\small Project director and contact}\\{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}}
\date{16 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Fold the nonzero residues of a prime field up to sign and
send a pair of ranks to its folded difference and sum. We classify
complete bipartite graphs of minimum image rank and show that any
two edges, or three disjoint edges with acyclic image, extend to a
spanning tree with forest image. We also pair all positive degree
lists on one side with those on the other by such trees. The proof
of the latter assertion is a determinant identity for products of
truncated polynomials. It also gives degree pairing for distinct
edge sums. A separate determinant tests a prescribed tree shape.
\end{abstract}

\section*{Two ways of prescribing a tree}
Write $[x]$ for the representative in $\{1,\ldots,n\}$ of a nonzero
residue modulo the prime $2n+1$, up to sign. A pair of different ranks
$i,j$ determines two possible folded distances, according as we give
the ranks equal or opposite signs. The two distances themselves form
an edge. Can one choose a spanning tree whose image edges are also a
forest, while retaining some control over the original tree?

We answer this question in two ways. Part I studies prescribed edges.
We prove a rank inequality and classify its tight cases. We then
apply matroid intersection, including a test for a full star with one
additional prescribed edge. Part II prescribes degrees by a determinant
identity valid over arbitrary fields. These are separate existence
theorems. Neither supplies a specified abstract tree in general.

\paragraph{Related work.}
Postnikov's root-polytope triangulations already match the two sides'
degree vectors~\cite[Theorem 12.9 and Example 12.10]{post}. Our
determinant requires the witnessing trees to have independent product
vectors. This can impose distinct sums or acyclicity after folding.
The proof uses the classical Sylvester resultant and proves the
required integral basis change explicitly. The conclusion about
critical product spaces resembles the linear Vosper theorem of
Bachoc, Serra and Z\'emor~\cite{vosper}. Here the ambient algebra
has nilpotents. The argument will use its filtration and the
specific differential operator associated to squared ranks.
The extension at an arbitrary parent is related to the earlier
signed extension of a graceful order~\cite{signed}. We spell out
the weaker input needed here. We use circular distance modulo
$2n+1$ throughout. This convention is important when comparing
other notions of cyclic labeling.

\part*{I. Edge prescriptions}
Let $p=2n+1$ be prime. Ranks $1,\ldots,n$ identify the nonzero elements
of $\mathbb F_p$ up to sign, with $[x]$ the representative. Use the
edge permutation
\begin{equation*}
 \Phi(ij)=\{[i-j],[i+j]\},\qquad \Phi^2(ij)=\{[2i],[2j]\}.
\end{equation*}
For each rank $d$, the inverse images of all edges incident to $d$
form the path
\begin{equation*}
 P_d=([d],[2d],\ldots,[nd]).
\end{equation*}
The square formula follows by adding and subtracting the
two signed representatives, since exchanging signs merely permutes
the folded answers. Doubling permutes the ranks, so $\Phi$ itself
is a permutation. As $p$ is prime the multiples $d,2d,\ldots,nd$
represent different ranks. Consecutive terms have $d$ as one image
endpoint, accounting for all $n-1$ edges at $d$. Thus the
images of a star at $i$ form $P_{[2i]}$.

For disjoint nonempty rank sets $A,B$ of sizes $a,b$, put $s=a+b$.
Call their complete bipartite edge set a rectangle. Its rank here is
the largest number of its edges whose \textbf{images} under $\Phi$ form
a forest. This is the ordinary graphic rank after applying $\Phi$.

\textbf{Rank theorem.} Every rectangle has rank at least $s-1$. Suppose
$a,b\ge2$.

\par\noindent$\bullet$ For $s<n$, equality holds exactly when $A,B$ are the first $a$ and
  last $b$ entries of some $P_d$, in either order of the parts.
\par\noindent$\bullet$ For $s=n$ the image is always connected. It has a bridge exactly
  for the same end segments.
\par\noindent$\bullet$ In either case of end segments the image is connected on its $s$
  incident vertices. Its only bridge is pendant and comes from the
  two innermost members of the end segments.

\textbf{Prescription theorem.} In any rectangle, any two distinct edges
can be included in a spanning tree of the rectangle whose image is
a forest. This is sharp even in full rectangles and even when the
three prescribed edges and their images are both forests.

\textbf{Example.} At $p=11$ take the ranks $1,2$ and $4,5$.
The pairs $(1,4),(1,5),(2,4),(2,5)$ have images $(3,5),(4,5),
(2,5),(3,4)$ respectively. Thus the image is a triangle with a
pendant edge, of rank three. The ranks $1,2$ and $4,5$ occupy
opposite ends of the natural order.

For $s=n$ such a tree allows the circular extension
at any parent. The two sides and two edges are prescribed. The rest
of the tree shape remains free. Also, the image need not be increasing.
Here is the implication in detail. A graceful order of an $n$-vertex
tree uses $1,\ldots,n$ once each and all differences $1,\ldots,n-1$.
Write $D=|i-j|$ and $S=[i+j]$. Both $i+j$ and $2n+1-i-j$
are strictly greater than $D$. Thus if the image is an increasing
tree toward $n$, each smaller endpoint appears once and the
original order is graceful. Conversely distinct smaller endpoints
give a directed path up to $n$ from every vertex, so the image
is such a tree.

For a general image tree, orient it away from the rank of the
desired parent. Choose equal signs on the original endpoints
when the image head is $D$ and opposite signs when it is $S$.
These choices propagate consistently because the original graph
is a tree. The signed residues are distinct even up to sign.
Their folded edge distances are the heads and hence miss just
the parent's rank. Attaching the new leaf at residue zero gives
this last distance. This does not imply ordinary gracefulness.

\section{The truncated multiplication space}

Write $K=\mathbb F_p$, $L_j=K[t]/(t^j)$ and
\begin{equation*}
 u_i=\sum_{k=0}^{n-1}\frac{i^{2k}t^k}{(2k+1)!}\in L_n,\qquad
 V_A=\operatorname{span}(u_i:i\in A).
\end{equation*}
A product of subspaces denotes the span of pairwise products. The
rectangle rank is $\dim V_A V_B$. Indeed the first $n-1$ coefficients
of $u_i u_j$ are the scaled incidence rows in
the following precise sense. At $0\le k\le n-2$ the coefficient is
\begin{equation*}
 \frac{[i+j]^{2k+2}-[i-j]^{2k+2}}{2ij(2k+2)!}.
\end{equation*}
Indeed expand the two powers before folding. All denominators are
units. The vectors $(t^2,t^4,\ldots,t^{2n-2})$ for $1\le t\le n$
are affinely independent by the Vandermonde determinant on the squares.
Their differences therefore represent the graphic matroid. To see the
last assertion directly, a cycle sums to zero with appropriate signs,
while in a forest any relation would have zero coefficient at a leaf
and hence on its incident edge. Continue by deletion.
In particular the first $n-1$ coordinates already give an
injective map on the span of all such products.
The last coefficient vanishes for distinct ranks, by
$\sum_{k=0}^{n-1} i^{2k}j^{2(n-1-k)}=0$ and Wilson's theorem.
Keeping this last zero coefficient is useful for multiplication.

By Vandermonde on the distinct squares, $V_A$ has a basis whose first
nonzero terms have orders $0,\ldots,a-1$. Products supply all orders
$0,\ldots,s-2$. This proves the rank bound. When equality holds,
projection to $L_{s-1}$ is injective on the product space.

\subsection*{Geometric bases in the equality case}

Suppose $s<n$, both sizes are at least two and equality holds. Then
for units $h,g\in L_n$ and some $z$ of order one,
\begin{equation*}
 V_A=h\langle 1,z,\ldots,z^{a-1}\rangle,\qquad
 V_B=g\langle 1,z,\ldots,z^{b-1}\rangle.                    \tag{1}
\end{equation*}

First project to $L_{s+1}$. The annihilator of the product has
dimension two, with functionals $J,H$ of highest coefficient indices
$s,s-1$ respectively. More explicitly, on the product space both coordinates of
degrees $s-1,s$ are linear combinations of the first $s-1$ coordinates.
Subtract these combinations from the respective coordinate functionals.
This follows by the isomorphism of the product
onto $L_{s-1}$ under projection. The pairing $J(fg)$ on $L_{s+1}$ is
perfect by its nonzero antidiagonal and the zeros beyond it.
Consequently $H(f)=J(zf)$ with $z$ of order one. Both $V_A$ and
$zV_A$ are orthogonal to $V_B$, so their sum has dimension at most
$a+1$, hence exactly $a+1$ by the available orders. The same holds
on exchanging the parts.

In $V_A$ each successive requirement $z^j h\in V_A$, $j=1,\ldots,a-1$,
costs at most one dimension after the earlier requirements. The new
obstruction lies in $(V_A+zV_A)/V_A$. Thus there is a nonzero $h$
with all these powers in $V_A$. To see that no additional dimension is lost at each stage,
restrict the linear map $h\mapsto z^jh\bmod V_A$ to the previous
solution space. Its image lies in a line since $z^{j-1}h\in V_A$.
After $a-1$ steps at least one dimension survives. Our $h$ has order zero, since otherwise
one of the powers has order $a$, impossible in $V_A$. We get (1)
in $L_{s+1}$.

Lift these two bases to $f_0,\ldots,f_{a-1}$ and $g_0,\ldots,g_{b-1}$
in the original spaces. Every equality $f_i g_j=f_{i-1}g_{j+1}$
with indices in range holds also in $L_n$, by injectivity on products.
Using $j=0$ or $i=1$ gives (1) with common ratio
$f_1/f_0=g_1/g_0$.

\section{Differential restriction on a geometric basis}

Assume $n\ge8$ and choose a part of size $r+1\ge3$ in (1). Thus
$2\le r\le n-4$. Use the notation $V_A$ and $h$ for this part. The
operator
\begin{equation*}
 D_0=4t\frac{d^2}{dt^2}+6\frac{d}{dt}
\end{equation*}
is well defined on $L_n$, since $D_0(t^n)=2n(2n+1)t^{n-1}=0$.
Use $D=D_0+t^{n-1}$, where the second term is multiplication.
Then $D u_i=i^2u_i$. The lowering part supplies all coefficients
except the last. The last coefficient of $i^2u_i$ is one because
$i^{2n}=1$ and $(2n-1)!=1$ in $K$.

Put $t=x^2$ and $w=xh(x^2)$. On odd series $x f(x^2)$ ordinary
second differentiation gives $x(D_0 f)(x^2)$. Define, with derivatives
in $x$ for this display,
\begin{equation*}
 Q=(z')^2,\qquad P=z''+2(w'/w)z',\qquad R=w''/w+t^{n-1}.
\end{equation*}
They are even series, well defined through $t^{n-1}$. For example
the last is $Dh/h$, the first is $4t(dz/dt)^2$, and the middle one
is $D_0z+8t(dh/dt)(dz/dt)/h$. As $z$ has order one in $t$, each has
a unique expansion in $1,z,\ldots,z^{n-1}$. Use those representatives.
Invariance of $V_A$ under $D$ gives, for $0\le j\le r$,
\begin{equation*}
 Rz^j+jPz^{j-1}+j(j-1)Qz^{j-2}
         \in\langle 1,z,\ldots,z^r\rangle,                   \tag{2}
\end{equation*}
omitting terms with zero prefactor.

\textbf{Degree bounds.} In fact
\begin{equation*}
 \deg R\le2,\qquad \deg P\le3,\qquad \deg Q\le4,\qquad
 P_3=-2(r-1)Q_4,\quad R_2=r(r-1)Q_4.                       \tag{3}
\end{equation*}
Subscripts denote coefficients. The cases $j=0,1,2$ give initial
bounds $r,r+1,r+2$. For any $3\le l\le r$, take
$j=r-l+1,r-l+2,r-l+3$. The coefficient at $z^{j+l}$ must vanish,
since $r+3<n$. Hence
$R_l+jP_{l+1}+j(j-1)Q_{l+2}$ has three distinct roots. All three
coefficients vanish. For $l=2$ the two roots $r-1,r$ give (3).

\textbf{Identity.} With primes now denoting derivatives in $z$,
\begin{equation*}
 4QR=2Q P'-Q Q''+P^2-2P Q'+\tfrac34(Q')^2.                 \tag{4}
\end{equation*}
Use $d^2z/dx^2=Q'/2$ and
$(dw/dx)/w=(P-Q'/2)/(2\,dz/dx)$, then differentiate the latter
in $x$ and add its square. These computations can be made with
formal series lifts, before truncation. For precision, lifting
$Q$ from its representative incurs an error of order at least $t^n$,
which loses at most two orders on differentiating twice in $z$.
In the term with two derivatives the multiplier $Q$ restores one
order. First derivatives lose at most one since $z/t$ is a unit.
The extra term $4Qt^{n-1}$
from $R$ has order at least $n$. Losing at most one degree
in $t$ in (4) still gives equality through degree $n-2$ in $z$.
By (3) the degrees are at most six, so (4) is a polynomial identity.

\textbf{Changing the parameter.} We may work over an algebraic closure.
Replacing $z$ by $Z=z/(1-u z)$ preserves (1) with $h$ multiplied
by $(1-u z)^r$ and an analogous change in the other part. The
polynomial $Q$ changes to $(1+u Z)^4 Q(Z/(1+u Z))$. This follows
by differentiation and agrees to all coefficients by (3). Thus
roots of $Q$ can be counted on the projective line, with multiplicity
$4-\deg Q$ at infinity. Zero is a simple root. If $z=c t+\cdots$,
then $Q'(0)=4c$ and $P(0)=6c$.

There must be a repeated root. Otherwise put an ordinary nonroot at
infinity by such a change, so the four roots are simple and finite.
At each root $\alpha$, (4) forces $P(\alpha)/Q'(\alpha)$ to be
$1/2$ or $3/2$. In the partial fractions of $(P-Q'/2)/Q$, each
residue is zero or one, with one at zero. Their sum is the coefficient
at $1/z$ at infinity, equal by (3) to $-2r$. This is impossible
since $0<2r+1\le 2r+4<p$.

Put a repeated root at infinity. Now $\deg Q\le2$, so $P_3=R_2=0$.
The degree-four term of (4) forces $P_2=0$, and (2) at $j=r$
gives $R_1=0$. Thus for some $\beta,S,\lambda$,
\begin{equation*}
 Q=4cz+\beta z^2,\qquad P=6c+S z,\qquad R=\lambda.
\end{equation*}
If $\beta=0$, (4) gives $S=\lambda=0$, contrary to the nonzero
eigenvalues in (2). At the other root $-4c/\beta$ the two choices
of $P/Q'$ give $S=2\beta$ or $3\beta$. The quadratic coefficient
in (4) gives $\lambda=(S-\beta)^2/(4\beta)$.

The matrix in (2) is triangular. Its diagonal for $0\le j\le r$ is
therefore either
\begin{equation*}
 \beta(j+1/2)^2\qquad\text{or}\qquad \beta(j+1)^2 .
\end{equation*}
These are precisely the rank squares on this part. In particular
$\beta=d^2$ for some nonzero $d\in K$. The first choice gives a
terminal segment of $P_{[d]}$, since $[d(j+1/2)]=[d(n-j)]$.
The second gives an initial segment. The other part uses the same
$Q$, so if its size is at least three, its segment is at the other
end by disjointness.

\subsection*{The smaller cases}

If the other part has size two in (1), use
$d^2z/dx^2=2c+\beta z$ through $t^{n-2}$ to get
\begin{equation*}
 z=(2c/\beta)(\cosh(dx)-1)\pmod {t^n}.
\end{equation*}
Here and below series in $x$ use $t=x^2$ and only factorials below
$p$. Thus $V_B$ contains a nonzero vector which stays in $V_B$ upon
multiplication by $\cosh(dx)$. In the basis $u_{[jd]}$, $1\le j\le n$,
this multiplication has a nonzero entry between each consecutive
pair and no other off-diagonal entries. Indeed multiply
$\sinh(jdx)$ by $\cosh(dx)$ and divide by $jdx$. The zeroth term
at the first end vanishes and $[(n+1)d]=[nd]$ at the last end.

On a path with $n\ge4$, a vector supported on a pair can have its
image supported on the same pair only if the pair consists of an
endpoint and its neighbor. If just one coordinate is active, all
its neighbors must be in the pair. If both are active, adjacent
coordinates have a private outside neighbor, and two nonadjacent
coordinates cannot have identical neighbor sets. This proves the
required description for the smaller part too.

When $a=b=2$, rank three means the four images contain a cycle.
A four-cycle is impossible. In characteristic two use a primitive
$p$-th root $\xi$ in an extension field and put $v_i=\xi^i+\xi^{-i}$.
For parts $\{a,c\},\{b,d\}$ we would have
$(v_a+v_c)(v_b+v_d)=0$, since $v_i v_j$ is the sum of the two
$v$ values at the image endpoints, and each occurs twice. But
the $v_i$ for distinct ranks are distinct, by the quadratic with
roots $\xi^i,\xi^{-i}$.

After naming the three preimages in a triangle as $ab,ad,cb$,
choose signs so that the first two meet at $[a+b]$ and the first
and third at $[a-b]$. The other inputs are then
$[d]=[2a+b]$ and $[c]=[2b-a]$. For instance the common image endpoint
$[a+b]$ forces $[d]=[2a+b]$ because the other preimage choice
would repeat $[b]$. Likewise the second common endpoint forces
$[c]=[2b-a]$. The remaining equality is
$[3a+b]=[3b-a]$, giving $b=2a$ or $a=-2b$. Thus the parts, up
to a common scale and interchange, are $\{[1],[3]\}$ and
$\{[2],[4]\}$. These are the terminal and initial pairs of $P_2$.

With $s<n$ and $n<8$, the only additional sizes to check are $2,3$
at $n=6$. For a direct check multiply the pair by a common scale so
it is $\{1,c\}$. The following are all rank-four cases. They follow
by trying the four triples from its complement at each $c=2,\ldots,6$
and are also covered by the verifier.

\begin{center}
\begin{tabular}{ccc}
\toprule $c$ & Triple & Path scale\\\midrule
2 & $4,5,6$ & 1\\
3 & $2,4,6$ & 2\\
4 & $2,3,5$ & 5\\
6 & $2,3,4$ & 6\\\bottomrule
\end{tabular}
\end{center}

\section{End segments and bridges}

For the converse, scale to $d=1$ in the statement. This multiplies
both image endpoints by a common unit up to sign. Use ranks $i$ and
$n-j$ with $1\le i\le a$ and $0\le j<b$. Measured downwards from
$n$, the image endpoints are
\begin{equation*}
 i+j,\qquad \max(j-i,i-j-1).
\end{equation*}
All lie in $[0,s-1]$. Each positive index has an edge to a smaller
index, so the graph is connected there. Its last vertex has degree
one. There are no other bridges. Start with $a=b=2$, a triangle
and a tail. Adding a row or column preserves all edges and gives
the former last vertex a second edge to a smaller index, as well
as introducing a new last vertex. The graph below the former last
index was connected, so the two edges now lie on a cycle. Every
other new edge except the new pendant one joins two old vertices.
This proves the assertion by induction.

For $s=n$ the rank bound already gives connectivity. If there is a
bridge, remove its original endpoint from a part of size at least
three. The smaller rectangle has rank exactly $n-2$, since the
bridge is gone. It is an equality case of \S{}1--2. The unique unused
rank is precisely the gap between the two end segments, so putting
that rank back gives the same description on the full set. Such a
part of size three or more always exists here, since $n=4$ does
not give a prime $2n+1$. This proves the rank theorem.

\section{Extending prescriptions}

Deleting two edges from a rectangle with $a,b\ge2$ leaves rank at
least $s-2$. If the original rank is at least $s$ this is immediate.
Otherwise at most one edge was a bridge. Remove a nonbridge first.

Let $F$ consist of two prescribed edges. Consider the two graphic
matroids, before and after the edge permutation, contracting $F$
in each. Contraction is valid since the two edges are independent
in both. By Edmonds' matroid intersection theorem~\cite{edm}
it suffices that for every partition of $A\cup B$ into $k$ blocks
keeping the ends of each edge in $F$ together, we have
\begin{equation*}
 r_\Phi(F\cup E_{\rm cross})\ \ge\ |F|+k-1,                 \tag{5}
\end{equation*}
where $E_{\rm cross}$ comprises all original rectangle edges between
blocks. Indeed for any subset $U$ of the remaining edges, take the
components of $F\cup U$ as blocks. Its contracted original rank
is $s-k-|F|$. The complement of $U$ among the remaining edges
contains $E_{\rm cross}$, giving contracted image rank at least
$k-1$. This is the required rank sum $s-1-|F|$.

\par\noindent$\bullet$ If the edges are adjacent, take their three endpoints and one
  vertex per other block. All edges of the rectangle on these
  $k+2$ vertices are available in (5), which suffices. This argument
  works for any prescribed star, since its image lies on a path.
\par\noindent$\bullet$ If they are disjoint in different blocks, take their four endpoints
  and one vertex per other block. Again we have the full rectangle
  on $k+2$ vertices.
\par\noindent$\bullet$ If disjoint in the same block, the four endpoints and one vertex
  per other block give $k+3$ vertices. Their rectangle is missing at
  most two edges, so the deletion bound gives rank at least $k+1$.

For later use the same test is necessary for any prescribed
forest $F$ with acyclic image. A spanning tree extending it must
use at least $k-1$ crossing edges. They and $F$ must be independent
in the image. Sufficiency follows from the same contraction argument,
whose rank subtraction uses only that $F$ is independent in both
matroids.

This proves the prescription theorem. The limit of two arbitrary
edges cannot be increased. Take $n\ge5$, $A=\{1,2\}$,
$B=\{3,\ldots,n\}$, and prescribe
\begin{equation*}
 (1,3),\quad (1,4),\quad (2,4).
\end{equation*}
These are a path. Their images $(2,4),(3,5),(2,[6])$ are a forest.
In a spanning image the vertex $1$ requires the edge from $(2,3)$.
Adding that edge creates a cycle in the original graph.

\section{Three disjoint edges}

In the notation of the rectangle theorem, let $F$ consist of three
vertex-disjoint edges of the rectangle. They extend to a spanning tree
of the rectangle whose image is a forest \textbf{if and only if} their images
are acyclic. In particular at full order the image is a tree.
This leaves the shape free. The earlier three-edge counterexample is a
path, so the matching hypothesis matters.

Necessity is immediate. Assume acyclicity and contract $F$ in both
matroids as in the proof of (5). For every partition into $k$ blocks
keeping prescribed pairs together, we need image rank at least $k+2$
on the prescribed and crossing edges. If the three pairs occupy
three blocks, use all six ends and a representative of every other
block. The full rectangle on $k+3$ vertices is available. If they
occupy two blocks, take the same selection, now of size $k+4$.
Only the two unprescribed edges between the two pairs in one block
can be absent. The two-deletion bound gives $k+2$.

Now all pairs are in a single block. For $k=1$ the hypothesis suffices.
Select their six ends and one representative from each other block.
Write $X,Y$ for the sets of representatives on the two sides,
and $A_0,B_0$ for the two triples of ends. Suppose, exchanging
sides if necessary, that $|Y|\ge2$. The full rectangle
$(A_0\cup X)\times Y$ has order $s'=k+2\le n-3$. If its rank exceeds
$s'-1$ we are done. Otherwise its two parts are opposite end segments
of a scaled path. Normalize the scale to one. Write $a',b'$ for the
sizes of the initial and terminal segments respectively. Its image is
connected on $[n-s'+1,n]$ and has no other incident vertices.

The innermost rank of the segment $A_0\cup X$ has an available edge
to some member of $B_0$, by the matching if in $A_0$ and by crossing
otherwise. The latter rank lies in the gap $[a'+1,n-b']$. Its ordinary
distance from the innermost rank ($a'$ or $n-b'+1$) is at most
$n-s'$. Thus the new image edge meets a previously isolated vertex
and increases rank.

There remain one representative, or two on opposite sides. In the
first case the available graph on the selected vertices is a three-edge
star plus the matching. In the second it is two four-edge stars sharing
their central edge plus the matching. There are respectively six and
ten edges. A simple graph of rank $r$ has at most $\binom{r+1}2$ edges,
with equality only for a clique plus isolates, by summing over components.
So failure would force an image clique on four or five vertices.

Choose a star center $u$ among the representatives. Its edges map to
a subpath of $P_{[2u]}$ spanning the clique, since the star image is
a subgraph of this path and has one fewer edge than the clique has
vertices. Each chord of step $j$ along this subpath pulls back to
an edge incident to $[ju]$, by taking the half-difference of signed
multiples of $2u$. In the four-vertex clique the two step-two chords
would therefore pull back to adjacent matching edges. In the five-vertex
clique the three step-two chords and the two step-three chords force
two different vertices $[2u],[3u]$ of degree at least two after deleting
the first star. They differ from each other and from $u$ since $p\ge17$.
Only the second center can have such degree. These contradictions
finish the matroid intersection proof.

The direct search finds witnesses for all 52 and 14,544 admissible
matching prescriptions at orders 6 and 8 respectively, counting
rectangles up to exchange of sides. It builds both forests directly.

\section{Connected prescriptions}

Suppose a nonempty prescribed tree $F$ on $U\cup V$ has acyclic image,
where $U\subseteq A$ and $V\subseteq B$. For $X\subseteq A\setminus U$
and $Y\subseteq B\setminus V$ put
\begin{equation*}
 H(X,Y)=F\cup (U\times Y)\cup(X\times V)\cup(X\times Y).
\end{equation*}
Here and below $F$ denotes the set of its edges in expressions
involving unions or cardinalities. A sufficient test for extension is that for every such $X,Y$
\begin{equation*}
 r_\Phi(H(X,Y))\ge |F|+|X|+|Y|. \tag{6}
\end{equation*}
In a partition as in (5), the entire prescribed tree lies in one
block. Choose a representative of every other block, putting the
representatives into $X$ or $Y$ according to their side. All the
listed unprescribed edges cross, giving (5).

If $V=B$ the test is exact. Each remaining vertex lies on side $A$
and any tree extending $F$ attaches it by a single edge to $B$,
since two such edges would close a cycle through $F$. Thus the
edges used for any subset $X$ give the required rank. This is
also Rado's independent transversal criterion~\cite{rado} after
contracting the image of $F$. The case $U=A$ is symmetric.

\textbf{Why necessity can fail.} At $p=13$ take $A=\{1,2,3\}$,
$B=\{4,5,6\}$ and $F=\{(1,4),(1,6),(2,6)\}$. Its image spans
$\{3,4,5,6\}$ connectedly. With $X$ empty and $Y=\{5\}$, the
two new images are $(4,6),(3,6)$, so there is no rank increase.
Nevertheless adding $(3,4),(3,5)$ works. Their images are
$(1,6),(2,5)$. The extra vertex on the other side allows the
connection that the test disallows.

\subsection*{A star with one extra edge}

Fix $u,v\in A$ distinct and $j\in B$, with $|B|\ge2$. Prescribe
all edges at $u$ together with $vj$. Assume their images are acyclic.
Then extension fails exactly when there are a scale $d$ and a set
$C\subseteq A\setminus\{v\}$ containing $u$, $|C|\ge2$, such that
the following two conditions hold.

\par\noindent(1) $C,B$ are opposite end segments of $P_d$.
\par\noindent(2) Both endpoints of $\Phi(vj)$ belong to the \textbf{last}
$|C|+|B|$ vertices of $P_d$ in the order starting at $[d]$.

Indeed in (6) take $C=\{u\}\cup X$. For empty $X$ independence was
assumed. Otherwise the rectangle $C\times B$ has order $s'<n$ and
rank at least $s'-1$, while (6) requires $s'$. Thus it fails precisely
when equality holds and the extra edge is spanned. By the rank theorem
and the scaled description in Section 3 its only nonsingleton image
component is exactly the terminal segment in condition 2. This proves
both directions and gives a search over scales, ends and segment sizes
instead of all subsets.

\part*{II. Prescribing degrees}

Let $A,B$ be fixed sets of $a,b\ge1$ names, and put $m=a+b-1$.
A possible degree list on $A$ consists of positive entries summing to
$m$. The entries are indexed by the \textbf{individual vertices}.
The two sides have equally many lists,
\begin{equation*}
 M=\binom{m-1}{a-1}=\binom{m-1}{b-1}.
\end{equation*}

\textbf{Pairing theorem.} In each of the following settings there is a
bijection of the lists on $A$ with those on $B$ such that every paired
combination occurs on a spanning tree of the complete bipartite graph
with the indicated property.

\par\noindent(1) For $p=2n+1$ prime, put $A,B$ on arbitrary disjoint sets of ranks
   in $1,\ldots,n$. Require the images of the edges under
   $\Phi(ij)=\{[i-j],[i+j]\}$ to be a forest, where brackets fold
   up to sign modulo $p$.
\par\noindent(2) Assign field elements to the names, distinct within each side.
   The characteristic is zero or at least $m$. Require distinct edge
   sums, or equivalently distinct differences directed from one part
   to the other, by negating one part in the sum version.
\par\noindent(3) Put the names of $A$ at $0,\ldots,a-1$ and those of $B$ at
   $a,\ldots,m$. Require an ordinary graceful labeling. This follows
   from the second setting because the directed differences are positive
   and at most $m$. In this case a monotone path through the rectangular
   array of differences also gives a direct pairing.

In particular one entire side of degrees can be prescribed in the
circular construction, on any full bipartition
of the rank set. This statement and the
two-edge prescription impose different
conditions. No simultaneous prescription is assumed. The tree shape
is still free. Even prescribed degrees on \textbf{both} sides together
cannot generally be required. For example in setting 3 with
$a=b=3$, giving degree three to the middle rank on both sides
forces the two stars at $1$ and $4$, missing length five.

\section{An identity for products of truncated polynomials}

Work over any field in $K[t]/(t^m)$. Use vectors
$u_i$ for $i\in A$ and $v_j$ for $j\in B$, viewed as polynomials
in this ring. Let $U_0$ be the square matrix of the coefficients
of $u_i$ in degrees $0,\ldots,a-1$, with the vectors as columns.
Use $V_0$ for the corresponding first $b$ coefficients of the $v_j$.
For each edge $ij$ take the vector $u_i v_j$.

Use variables $x_i,y_j$. For each spanning tree $H$ take its
oriented incidence determinant $\tau(H)$ deleting a fixed vertex,
with edges directed from $A$ to $B$ and the edges indexing rows.
Use the same edge order in the determinant of their product vectors.
Form
\begin{equation*}
 P(x,y)=\sum_H \tau(H)\det[(u_i v_j)_{ij\in H}]
       \prod_{i\in A} x_i^{\deg_H i-1}
       \prod_{j\in B} y_j^{\deg_H j-1}.
\end{equation*}
Here the product vectors are rows in increasing coefficient
order and the corresponding edge order is used for the incidence
rows. The two signs change together under a row permutation. The matrix
$C$ of coefficients of $P$ has the $M$ monomials of degree $b-1$
in $x$ indexing its rows, and those of degree $a-1$ in $y$
indexing its columns.

\textbf{Identity.} Up to the overall choice of sign from the orderings,
\begin{equation*}
 \det C=\pm(\det U_0)^{\binom m a}(\det V_0)^{\binom m b}.     \tag{7}
\end{equation*}
In particular, when these initial coefficient matrices are invertible,
the determinant expansion gives the pairing theorem for the condition
that the $m$ product vectors are independent. In each selected nonzero
entry at least one tree term is nonzero.

\subsection*{Proof of (7)}

Write $f=\sum_i x_i u_i$ and $g=\sum_j y_j v_j$.
By Cauchy--Binet, deleting the column at vertex $i_0\in A$ gives
\begin{equation*}
 x_{i_0} P(x,y)=
 \pm\det[\, (u_i g)_{i\ne i_0},\, (f v_j)_{j\in B}\,].        \tag{8}
\end{equation*}
Indeed, weight each product vector by $x_i y_j$ and multiply by the
reduced incidence matrix. The incidence minors are zero off spanning
trees. Factor the variables out of the remaining vertex columns.
For example before factoring, the column for vertex $i$
on the first side is $-x_i u_i\sum_j y_jv_j$ and the column
for $j$ on the second side is $y_jv_j\sum_i x_i u_i$.
The sum over trees before division contains the factor
$\prod_i x_i\prod_j y_j$. Exactly the factor $x_{i_0}$ survives
on the left after division. The same reasoning works upon deleting
a vertex of $B$.

Under changes of the two vector lists by invertible matrices $S,T$
on the right, $P$ becomes
\begin{equation*}
 (\det S)(\det T) P(Sx,Ty).
\end{equation*}
For example, this follows directly by applying the maximal-minor
transformation to the full matrix with columns $(u_i g),(-f v_j)$.
Its signed minors are $(x,y)$ times a common signed $P$ by (8).
For right multiplication by $\operatorname{diag}(S,T)$ the minor
vector transforms by the determinant times the inverse matrix,
by cofactor expansion. In detail, if $W$ is the rectangular matrix of all columns
and $c(W)$ is the signed column of its maximal minors, expansion of
a determinant with one extra row gives
$c(WD)=\det(D)D^{-1}c(W)$ for invertible $D$. Apply this with
$D=\operatorname{diag}(S,T)$ and $W$ evaluated at $(Sx,Ty)$.
The input variable changes cancel that inverse.

The determinant of substitution by $S$ on degree $b-1$ monomials is
$(\det S)^{(b-1)M/a}$. Triangularize over an algebraic closure and
multiply the diagonal monomials, in which every variable has the same
total exponent. Thus $\det C$ scales by the powers in (7), since
$M+(b-1)M/a=\binom m a$ and similarly on the other side.
It suffices to treat the case of identity initial matrices. Singular
cases then follow as polynomial identities over an infinite extension
or by using indeterminate entries first.

Number each side from zero in these bases. A product at $ij$ starts
with $t^{i+j}$, taking zero if this is out of range. A nonzero
tree determinant on excess-degree indices $\alpha,\beta$ requires
\begin{equation*}
 \sum_i i\alpha_i+\sum_j j\beta_j
 \ \le\ \binom m2-\binom a2-\binom b2=(a-1)(b-1).
\end{equation*}
This compares the sum of the initial orders with the sum of all
coefficient indices in a determinant term. At equality the answer
depends only on the initial terms. In any determinant term for $C$
itself, the total of the left sides equals $M(a-1)(b-1)$ by
symmetry of the monomial lists. Therefore equality is required
entry by entry. We can replace all $u_i,v_j$ by $t^i,t^j$.

For these pure powers put $r=a-1$, $l=b-1$. Formula (8), omitting the
column at $i_0=r$, is the determinant of
\begin{equation*}
 g,tg,\ldots,t^{r-1}g,\quad f,tf,\ldots,t^{l}f .
\end{equation*}
No products are truncated here. Expanding in the last degree removes
the last column and its coefficient $x_r$. This leaves the Sylvester
determinant of $f,g$, up to sign. Its coefficient matrix has determinant
$\pm1$ over the integers. To see this, set $x_r=1$ and write
$f(t)=\prod_{k=1}^r(t-z_k)$ in new indeterminates. The determinant now
equals $\pm\prod_k g(z_k)$, by reduction modulo the monic $f$ followed
by evaluation at its roots. The coefficients in $y$ are up to sign
the monomial symmetric polynomials for all partitions in an
$r$ by $l$ rectangle. They are a basis over the integers of symmetric
polynomials of individual degrees at most $l$.

The $x$ monomials become, up to sign, products of at most $l$
elementary symmetric polynomials. These form another integral basis
of the same space. In lexicographic order their distinct leading
partitions are the conjugates of the lists of factor indices, with
leading coefficient one. This triangular change proves the claim
and (7), including over fields of positive characteristic by reduction.
The empty list cases have determinant one up to sign.

\section{Specializations and a direct formula}

In the first setting take the $u_i,v_j$ of
Part I, keeping
only the first $m$ coefficients. Both initial matrices are invertible
by Vandermonde on the rank squares. Independence after truncation
implies independence in the full space, hence a forest in the image.
In the second setting take the truncated exponentials
$\sum_{k<m} c^k t^k/k!$ at a field element $c$. The product is the
corresponding vector at the sum. All factorials are units and
Vandermonde again applies.

For a direct proof of the one-side conclusion in the applications,
choose the $y_j$ so $g$ starts at degree $b-1$, with all $y_j\ne0$
by interpolation. Delete a $B$ column in (8). The $a$ columns
$u_i g$ span exactly the last $a$ degrees. On the first $b-1$ degrees
the remaining columns are the projections of $b-1$ elements $v_j$
multiplied by $f$. Those projections are a basis, and multiplication
by $f$ is triangular with diagonal $\sum x_i$. Thus $P(x,y)$ at this
choice is a nonzero constant times $(\sum_i x_i)^{b-1}$, with every
coefficient nonzero under the stated characteristic conditions.
This last argument alone does not give the bijection.

\subsection*{Further consequences of the determinant}

The signed identity also works over any commutative ring with identity.
Fix the orderings once. Both sides of (7) are polynomials with integer
coefficients in the input coefficients and agree over the rational
function field of characteristic zero. The same sign therefore works
after every specialization. If both initial determinants are units,
$C$ is invertible. Reducing modulo any fixed maximal ideal gives
a pairing with each selected tree determinant nonzero modulo that ideal.
Over a local ring the selected determinants are then units themselves.
This does not require the factorial denominators of the exponential
specialization.

For example, on separated integer intervals the initial matrices
of $(1+t)^i$ for $0\le i<a$ and $(1+t)^j$ for $0\le j<b$ are
unit triangular. Their products carry the indices $i+j$. The
matrix of product coefficients is unimodular exactly for a complete
set of different indices, since the indices lie in $[0,m-1]$.
Reversing the low ranks turns these into differences $1+i+j$.
This proves unimodularity of the entire pairing matrix over the
integers in this normalization, a stronger certificate than just a
permutation in its support.

\part*{III. A fixed tree}

\section{A certificate for a prescribed shape}

Return to $p=2n+1$ prime and now set $m=n-1$. Fix a tree $T$ of order $n$ and a bijection $f$ onto $1,\ldots,n$. Denote the image graph by $R_f$. Work in $\mathbb F_p$. Define
\begin{equation*}
 w_a=\frac{1}{(2a+1)!},\qquad
 F_k(x,y)=\sum_{a+b=k}w_aw_b x^a y^b.
\end{equation*}
\begin{equation*}
 P_T(X)=\det\big(F_k(X_v,X_u)\big)_{vu\in E(T),\ 0\le k<m}.
\end{equation*}
Fix an order on the rows. For $X_v=f(v)^2$,
\begin{equation*}
 P_T(X)\ne0\quad\Longleftrightarrow\quad R_f\text{ is a tree}.          \tag{9}
\end{equation*}
In fact
\begin{equation*}
 F_k(i^2,j^2)=
 \frac{S^{2k+2}-D^{2k+2}}{2ij(2k+2)!}.
\end{equation*}
Expand $(i+j)^{2k+2}-(i-j)^{2k+2}$. The denominator is nonzero and
the even powers are unchanged by folding. The $n$ points
$(t^2,t^4,\ldots,t^{2m})$ for $1\le t\le n$ are affinely independent
by Vandermonde, since the squares are distinct. Thus the row and
column rescalings leave exactly the independence test on the $m$
incidence vectors of $R_f$. This proves (9).

The $n$ rank squares are the roots of $x^n-1$. There is an additional
relation in this characteristic,
\begin{equation*}
 w_aw_{m-a}=1,\qquad
 F_m(x,y)=\frac{x^n-y^n}{x-y},\qquad
 F_{m-j}(x,y)=\big(4x\partial_x^2+6\partial_x\big)^j F_m(x,y).
\end{equation*}
The first equality follows from Wilson's theorem since the complementary
factorial to $(2a+1)!$ is $(p-1-(2a+1))!$. The lowering operator takes
$w_ax^a$ to $w_{a-1}x^{a-1}$ for $a>0$ and kills constants. This also
makes clear why using the extra column $F_m$ directly fails on every
distinct pair of rank squares.

\section{Alternation and a root test}

Put $\Delta(X)=\prod_{i<j}(X_j-X_i)$, and let $\operatorname{Alt}$
be the sum over permutations of the variables with their signs.
For any homogeneous polynomial $g$ of degree $m$,
\begin{equation*}
 \operatorname{Alt}(gP_T)=C(g)\Delta.
\end{equation*}
This follows by divisibility and total degree. A nonzero $C(g)$
suffices for a connected $R_f$ by substituting the rank squares.
A nonzero certificate also permits prescribing \textbf{one} rank at
\textbf{one} specified vertex. Multiply the squares by a common nonzero
square to obtain that value, using homogeneity in (9).

Choose a root $r$. Order all nonroot vertices in any way, put $r$
last and order rows by the corresponding nonroot child. With
$g=X_r^m$, write $C_r=C(g)$. Then
\begin{equation*}
 \operatorname{Alt}_{V-\{r\}}\big(P_T|_{X_r=0}\big)
       =C_r\Delta(X_{V-\{r\}}).
\end{equation*}
Indeed, in the coefficient of the powers $0,1,\ldots,m$ in the full
alternation, the power $m$ from $g$ must go to the last variable.
The remaining exponents come from $P_T$ with zero at $r$. The
simultaneous use of the same child order in the determinant and
alternation makes $C_r$ independent of that order. The zero here is
only for coefficient extraction. It is not a vertex at rank zero.

For a star rooted at its center, $C_r=m!\prod_{k<m}w_k\ne0$, by
factoring the columns of the Vandermonde on the leaves. An arbitrary
root need not succeed. For edges $01,12,03,04$ and $p=11$ the root
values in vertex order are $2,9,0,2,2$.

\section{Computing the scalar by subtrees}

In a determinant term give each edge a different column index
$k\in[0,m-1]$ and split $k$ between its ends as $a+b=k$ with
weight $w_aw_b$. At each vertex sum all received powers. We retain
only terms having root sum zero and all other sums distinct in
$[0,m-1]$. The sign is the product of the signs of the column
permutation and the nonroot sum permutation.

For a rooted subtree \textbf{including its incoming edge}, keep two sets
$I,J$ of equal size recording the used columns and the vertex sums
inside the subtree. The power delivered across that edge to its outside
parent is exactly
\begin{equation*}
 d=\sum I-\sum J.
\end{equation*}
No additional index is required. Multiply child tables using disjoint
unions of each set. On concatenating entries $(I,J)$ and $(K,L)$
use sign $(-1)^{\operatorname{inv}(I,K)+\operatorname{inv}(J,L)}$,
where $\operatorname{inv}(I,K)$ counts pairs in $I\times K$ with
first index larger. Start with the empty entry of value one.

For the resulting table at a new nonroot vertex put $t=\sum I-\sum J$.
Choose an unused column $k$ and unused vertex sum $b$ with
$0\le b-t\le k$. Prepend $\{k\},\{b\}$ using the same shuffle signs
and multiply by $w_{b-t}w_{k-b+t}$. The new delivery is $k-b+t$.
Require delivery zero if the parent is the root. At the root just
multiply the child tables. The full entry is $C_r$. For instance, on a leaf the incoming column $k$ can leave
power $b$ at the leaf for each $0\le b\le k$, delivering the
remaining $k-b$ to the parent. For two child entries, all cross
inversions depend only on their index sets. Thus summing coefficients
before combining children preserves both signs. The use of two
shuffle signs also makes the result independent of the order of the
children. These rules
include every retained term once by the unique decomposition into
child subtrees and the incoming split.

\section{The extra constraint for ordinary lengths}

For an order $f$, sort its lengths as $d_1\le\cdots\le d_m$. The
following two conditions on the \textbf{same order} are equivalent together
to gracefulness, after subtracting one from the ranks:
\begin{equation*}
 P_T(f^2)\ne0,\qquad d_j\ge j\quad(1\le j\le m).
\end{equation*}
Indeed if $R_f$ is a tree, root it at $n$. Each $D$ is at most the
child rank of its edge, and the child ranks are exactly $1,\ldots,m$.
Thus $d_j\le j$ for all $j$. Conversely an ordinary graceful order
makes $R_f$ an increasing tree, by the outdegrees from $D$ to $S$.

The lower inequalities separately are always feasible, even with a
specified extreme edge. Start with that edge at $1,n$. Grow a connected
subtree one vertex at a time, keeping each bipartition class in a block
growing inwards from its own end. When adding the $k$-th edge, the new
vertex and its old neighbor have total distance from their own ends
at most $k-1$, so their distance is at least $m+1-k$. This proves the
lower inequalities. The claim that the two sets of orders intersect
is still the original problem.

\section{Computational checks}
The proof uses one small enumeration, the four rows in Section 2.
The remaining tests give independent checks on the claims. The
repository includes the scripts, generator and exact small sample.

\paragraph{Rank and extension.}
Direct graph enumeration through $n=11$ tested 84,591 rectangles
with both sides of size at least two up to interchange, including
1,958 equality cases and 756 with a bridge. Through $n=8$ the tests
covered 15,904 pairs of deletions from tight rectangles, 77,637
two-edge prescriptions and 14,596 acyclic three-edge matching
prescriptions. A separate calculation checked 466 eigenvectors and
756 instances of the differential identity. Through $n=6$ we compared
(6) against all common-tree completions of 8,072 nonempty connected
prescriptions with acyclic image. There were 12 extendible prescriptions
missed by (6), all with vertices left on both sides. The star test with the center on the first side was
also compared with direct enumeration.

\paragraph{Degree lists.}
Direct enumeration gave 68,180 spanning-tree terms over 168 random
inputs in characteristics $2,3,101$ and 28 interval inputs. Of the
random inputs 72 were singular. We checked another 20,922 tree terms
on 54 circular inputs.

\paragraph{Prescribed shapes.}
For each of 12 sample trees, full alternation gave the same root
coefficients as the subtree computation, covering 64 roots and 45,008
rank permutations. There were 9,576 connected images and 526 graceful
orders. The determinant criterion also passed 1,800 random tests
through order 26. The optional shape generator enumerates unordered
multisets of branches at a unique centroid, or unordered pairs of
rooted halves at two centroids. These cases are disjoint since in
the first every branch has size strictly less than half. At the
admissible orders $2,3,5,6,8,9,11$ the root test found a nonzero
coefficient for every one of the $316$ shapes in total. General
nonvanishing and a simultaneous solution of the two requirements
for ordinary gracefulness remain open in this approach.

\section*{Proof status and contributions}
Akram Younso directed the project. AI agents developed the mathematical
arguments, wrote the exposition and implemented the checks. No independent
human verification is claimed. The proofs above are mathematical arguments.
The accompanying Lean file checks the square of the edge permutation, the end-segment descent, the order-six table and rank arithmetic. It does not formalize matroid intersection, differential rigidity or the determinant proof. The executable experiments test finite instances.
\paragraph{Reproducibility.}
The \href{https://github.com/Aky-lab/circular-tree-pairing/releases/tag/v1.0}{archived computational supplement, version 1.0},
contains the verification scripts, instructions and scoped formal checks.
The manuscript and TeX source are licensed under
\href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}.

\section*{Research support}
We welcome support for continued mathematical research, especially
access to computational resources for proof search, independent
verification and formalization. Interested laboratories can contact
the project director at the address above.
\end{document}